\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=27mm,headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{xcolor,booktabs,fancyhdr,microtype}
\definecolor{ink}{HTML}{163D57}
\definecolor{accent}{HTML}{00675D}
\usepackage[colorlinks=true,urlcolor=accent,citecolor=accent,linkcolor=ink,
  pdfauthor={Nikita Miropolskiy},pdftitle={Dual Coloring by square-zero substitution}]{hyperref}
\usepackage{enumitem}
\setlist{itemsep=3pt,topsep=4pt,parsep=0pt}
\fancypagestyle{first}{\fancyhead{}}
\newcommand{\field}{\mathbb F}
\newcommand{\mask}{[t]}
\newcommand{\smashO}{O^*(2^k)}
\newcommand{\lean}[1]{\texttt{\small #1}}
\newcommand{\heading}[1]{\par\medskip\noindent\textbf{\color{ink}#1}\quad}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\begin{document}
\thispagestyle{first}
{\noindent\large\color{accent}\textsc{Parameterized algorithms}\par}
\vspace{5mm}
{\noindent\LARGE\bfseries\color{ink}Dual Coloring by square-zero substitution\par}
\vspace{4mm}
{\noindent\large Nikita Miropolskiy\quad
\href{https://orcid.org/0009-0002-7493-5514}{\small 0009-0002-7493-5514}\par}
\vspace{5mm}
\begin{abstract}
A coloring with $n-k$ colors must save at least $k$ colors relative to the singleton partition.
We give a classical randomized $\smashO$ decision algorithm for arbitrary simple graphs.
In each color class the largest vertex is free. Every other vertex contributes one linear form to a commutative square-zero algebra. An involution cancels the recursive contribution of a selected vertex. A local change of coordinates then evaluates all choices at a root by one simultaneous substitution. We prove a one-sided error bound below $1/128$. Lean proves the bound for two fixed programs on a word RAM with $O(k+\log(n+2))$ bits per word, including addresses. The time budget includes the computation of the sample width and the cost of supplying the random bits.
\end{abstract}

\section{The decision problem}
For a simple graph $G$ on $n$ vertices and $0\le k\le n$, \emph{Dual Coloring} asks whether $\chi(G)\le n-k$. We use $\chi(\varnothing)=0$ and suppress polynomial factors in $n+2$ in $O^*(\cdot)$. Akmal and Koana~\cite{ak} obtained a randomized $O^*(2^{3k/2})$ algorithm via co-triangle packing. Tonyal{\i}~\cite{ton} gives a randomized $O^*(2.2469^k)$ bound using partial modulators. Our approach uses a different measure of a partition. The degree of a monomial records the total saving.

\begin{theorem}\label{thm:main}
There are two fixed programs and a constant $D$ with the following property. Given $n$, the first program computes $b$ with
\[
               128(n+1)\le q=2^b\le (128(n+1))^2 .
\]
For $0\le k\le n$, the second takes $n,k$, the adjacency matrix and $n^2$ independent uniform $b$-bit words. It rejects every no-instance on every such tape. For each yes-instance its rejection probability is strictly below $1/128$. Put $\ell=\lfloor\log_2(n+2)\rfloor+1$. The two transition budgets $T_s,T_c$ and the physical word width $W$ of Section~\ref{sec:machine} satisfy
\[
       T_s+n^2b+T_c\le(n+2)^D 2^k,\qquad W\le k+D\ell+3 .
\]
\end{theorem}

Both programs and the exponent are chosen before the input dimensions. No advice about the field or the graph is supplied. The first edition used exact natural arithmetic in its machine theorem. Here the proof also accounts for the sizes of intermediate values, data addresses and saved control frames.

\heading{Why a direct recurrence needs care.}
For each vertex we will sum over earlier vertices sharing its color. With one exponential table per vertex, spending another exponential pass separately for each such choice would lose the target bound. The key step is to store the scalar weights of \emph{all} choices first and then apply a common substitution to this table.

\newpage
\section{Cliques and the partition identity}
Set $r=n-k$. In the original graph repeatedly delete a vertex of degree less than $r$. Any $r$-coloring of the remainder extends by reinsertion in reverse order. The same holds for synchronous rounds since each deleted vertex had fewer than $r$ neighbors at the beginning of its round. At most $n$ rounds suffice. Write $N$ for the remaining order. If $N\le r$ the answer is yes. For $r=0$ this includes only the empty input. Otherwise let $t=N-r$ and take the complement $H$ of the residual graph. Then
\[
                 1\le t\le k,\qquad \Delta(H)\le N-1-r=t-1.
\]
The classes of an $r$-coloring are cliques in $H$. The gain of a clique partition $\Pi$ is $\sum_{C\in\Pi}(|C|-1)=N-|\Pi|$. We may require gain exactly $t$, since splitting off a singleton from a nonsingleton decreases the gain by one. If $r=0<N$, no partition can attain gain $N$.

\heading{Algebra and tags.}
Work over a field $\field$ of characteristic two as in Theorem~\ref{thm:main}. Put
\[
 B=\field[e_1,\ldots,e_t]/(e_1^2,\ldots,e_t^2),
 \qquad L_u=\sum_{j=1}^t a_u^{j-1}e_j
\]
for distinct $a_u\in\field$. Write $e_S=\prod_{i\in S}e_i$ for $S\subseteq\mask$. Every element of $B$ with zero constant term squares to zero. Indeed, the square of a sum is the sum of the squares, and each nonempty square-free monomial squares to zero.

Fix the vertex order. For each earlier neighbor $u$ of $v$ in $H$ use a distinct indeterminate $y_{vu}$. Write $S_v$ for the set of those neighbors. Compute in increasing order
\begin{equation}\label{eq:h}
 h_v=\sum_{\substack{Q\subseteq S_v\\ Q\text{ a clique}}}
                \prod_{u\in Q} y_{vu}L_u h_u,\qquad P=\prod_v h_v .
\end{equation}
The empty clique contributes $1$. Hence $h_v^2=1$ in $B[y]$.

\begin{lemma}\label{lem:part}
For a clique $C$ let $v=\max C$ and set $w(C)=\prod_{u\in C\setminus\{v\}} y_{vu}L_u$.
Then $P$ equals the sum of $\prod_{C\in\Pi} w(C)$ over the clique partitions of $V(H)$.
\end{lemma}
\begin{proof}
Denote the partition sum on a set $S$ by $Z(S)$, with $Z(\varnothing)=1$.
Let $D$ be disjoint from $S$ and suppose $S_u\subseteq S\cup D$ for $u\in S$.
Writing $L_D=\prod_{u\in D}L_u$, we prove by induction on $|S|$ that
\[
                       L_D\prod_{u\in S}h_u=L_D Z(S).
\]
The empty case is immediate. Expand $h_v$ at $v=\max S$. A choice $Q$ meeting $D$ vanishes by a repeated linear form. For any surviving choice, each $u\in Q$ contributes another copy of $h_u$, and $h_u^2=1$ cancels both copies. Put $C=Q\cup\{v\}$, $S'=S\setminus C$, and $D'=D\cup Q$. The hypothesis persists because $v$ is later than every vertex in $S'$. Applying induction yields $L_Dw(C)Z(S')$. Summing according to the part containing $v$ proves the identity. We never divide by $L_D$. Take $D=\varnothing$ and $S=V(H)$.
\end{proof}

\newpage
\section{Reading the top coefficient}
We accept when the coefficient of $e_{\mask}$ in $P$ is nonzero after sampling the tags. The following argument explains both the choice of linear forms and the need for separate tags.

\begin{lemma}\label{lem:detect}
The top coefficient, regarded as a polynomial in the tags, is nonzero if and only if a clique partition of gain $t$ exists. In that case a uniform independent evaluation is zero with probability at most $t/q$.
\end{lemma}
\begin{proof}
Each part contributes one linear form per vertex other than its maximum. Thus only gain $t$ can contribute in degree $t$. For such a partition let $R$ consist of its $t$ nonmaximum vertices. In the expansion of $\prod_{u\in R} L_u$, terms surviving in degree $t$ correspond to bijections from $R$ to the generators. Their sum is the permanent of the matrix with columns $(1,a_u,\ldots,a_u^{t-1})^\top$. In characteristic two it equals the determinant, which is
\[
                      \prod_{\substack{u,v\in R\\ u<v}}(a_v-a_u)\ne 0.
\]
Different partitions may have the same $R$. Their tag supports, however, are distinct. Interpret each tag $y_{vu}$ as the edge $vu$. The resulting stars, together with all isolated vertices, have the parts as their connected components. Hence different partitions give different square-free monomials, so their coefficients cannot cancel as formal polynomials.

Fix one witness monomial. Give every variable outside its support an arbitrary value. Its coefficient remains nonzero since every original monomial has degree exactly $t$. In the remaining $t$ variables at least $(q-1)^t$ assignments give nonzero output. For $t=0$ the assertion concerns a nonzero constant. Otherwise write the polynomial as $yA+B$ in one of the remaining variables. The highest multilinear coefficient of $A$ is nonzero. Induction yields at least $(q-1)^{t-1}$ good choices for $A$, each excluding at most one value of $y$. The failure probability is therefore at most
\[
                1-(1-1/q)^t\le t/q<1/128 .
\]
The zero polynomial always evaluates to zero.
\end{proof}

\heading{An example of cancellation.}
Take $n=7$, $k=4$ and let $H$ be the disjoint union of a four-cycle with bipartition $\{0,1\},\{2,3\}$ and a triangle on $\{4,5,6\}$. Every original degree is four, so deletion at $r=3$ preserves the graph. Gain four requires the triangle and a perfect matching of the cycle. The two possible partitions have the same nonmaximum vertices $\{0,1,4,5\}$. Setting every tag to one makes their top coefficients cancel. Setting $y_{20}=0$ and leaving the other tags at one kills just one term. The resulting evaluation accepts.

\heading{Sampling and indexing.}
The program numbers the surviving vertices from zero, retains their order, and for $u<v$ reads word $v(v-1)/2+u$. These triangular row intervals are disjoint and lie in the first $n^2$ positions. Each such word is therefore uniform in the field and independent of the others. Unused words contribute the same multiplicity to successful and unsuccessful assignments. In the rank-zero case the empty product has top coefficient one. The program can use this convention even after every vertex disappears.

\newpage
\section{One simultaneous substitution per vertex}
Let $S_v=\{u_1,\ldots,u_m\}$ with $m<t$. Complete this list to $t$ distinct vertices of $H$. The $t$ corresponding Vandermonde columns form a basis. Let $P_v$ be the linear change sending these columns to $e_1,\ldots,e_t$ in order. It extends to an automorphism of $B$, since all linear forms square to zero and the inverse change has the same property.

Apply $P_v$ to copies of the stored elements $h_{u_i}$ and call the results $b_i$. For $i>m$ put $b_i=1$. The scalar weights of all allowed choices form a single array of $2^t$ entries,
\[
 f_v=\sum_{\substack{Q\subseteq[m]\\\{u_i:i\in Q\}\text{ a clique}}}
             \left(\prod_{i\in Q}y_{vu_i}\right)e_Q .
\]
Each entry is determined by one subset. A subset using an inactive slot has weight zero. The simultaneous endomorphism $\phi(e_i)=e_i b_i$ is well-defined since every image squares to zero. Equation~\eqref{eq:h} gives $P_v(h_v)=\phi(f_v)$.

\begin{lemma}\label{lem:factor}
Suppose $b_i^2=1$ for all $i$. The simultaneous substitution $\phi$ factors into $t$ involutions, each changing one generator. The factors can be computed with at most $t(t-1)/2$ updates of the pending multipliers.
\end{lemma}
\begin{proof}
Set $D_0=\mathrm{id}$. In increasing order of $i$, put
\[
 c_i=D_{i-1}(b_i)|_{e_i=0},\quad
 A_i(e_j)=
 \begin{cases}
    e_i c_i & j=i,\\
    e_j & j\ne i,
 \end{cases}
 \qquad D_i=A_i\circ D_{i-1}.
\]
All maps are algebra homomorphisms. The element $c_i$ is fixed by $A_i$ and $c_i^2=1$, so $A_i^2=\mathrm{id}$. Earlier steps fix $e_i$. Multiplication by $e_i$ discards all terms already containing $e_i$. Hence
\[
 D_i\phi(e_i)=A_i\bigl(e_iD_{i-1}(b_i)\bigr)=A_i(e_ic_i)=e_i .
\]
Each previously restored generator stays fixed. Thus $D_t\phi=\mathrm{id}$ and
$\phi=A_1\circ\cdots\circ A_t$. The current $D_{i-1}(b_i)$ is available by applying each earlier factor to every still pending multiplier.
\end{proof}

\heading{Evaluation order.}
The constant term of $h_{u_i}$ is one, so the hypothesis holds. Save the current multiplier at each elimination. Update all later entries before processing the next one. Apply the saved factors to $f_v$ in \emph{decreasing} order of $i$, then apply $P_v^{-1}$ to the resulting array. For $f=f_0+e_i f_1$ with both slices independent of $e_i$, the update is $f_0+e_i c_i f_1$. One dense product suffices. Using the full current multiplier in this product gives the same result once the terms containing $e_i$ are discarded. This is the version used by the formal program.

\newpage
\section{Computing the arrays}
\heading{Multiplication.}
The coefficient of $e_S$ in a product is the subset convolution $\sum_{U\subseteq S}f_Ug_{S\setminus U}$. We use the ranked transform of Bj\"orklund, Husfeldt, Kaski and Koivisto~\cite{bhkk}. For each $S$ form
\[
                 F_S(z)=\sum_{U\subseteq S}f_Uz^{|U|}
\]
by the subset zeta transform, and analogously form $G_S(z)$. Multiply at each $S$ through degree $t$, apply the inverse subset transform coefficientwise, and read degree $|S|$. Inversion leaves only pairs with union $S$. The degree requirement then forces disjointness. Each transform is a sweep through $t$ bits for each of $t+1$ ranks. Pointwise products use ordinary polynomial multiplication. The total arithmetic count is $O((t+1)^2 2^t)$. The formal implementation materializes the columns as arrays and shares their handles across ranks.

\heading{Changes of coordinates.}
The matrix with the chosen $t$ columns is invertible. Gaussian elimination gives $O(t^2)$ elementary row operations. A shear sending $e_j$ to $e_j+\lambda e_i$ adds a single correction per mask containing $j$ and missing $i$, with $j$ replaced by $i$. Scaling and swapping require one pass as well. The Lean construction uses an explicit interpolation and evaluation schedule at the distinct labels. Both directions use polynomially many row passes. In particular a change does not enumerate permutations of the generators.

\heading{Uniform field construction.}
Start with $\field_2$ and $d=1$ outside the image of $x\mapsto x^2+x$. For a current field $K$ and such a $d$, the polynomial $X^2+X+d$ has no root and hence is irreducible. With $\theta$ a root, the next field consists of pairs $a+b\theta$. The coefficient of $\theta$ in $(a+b\theta)^2+(a+b\theta)$ is $b^2+b$, so $d\theta$ lies outside the new image. The field order squares at each step. Stop at the first order at least $128(n+1)$. This proves both inequalities on $q$ in Theorem~\ref{thm:main}. Represent pairs by mixed-radix indices and build two operation tables from the preceding ones. Even the largest tables have polynomial size. Scalar inverses of nonzero elements follow by powering to $q-2$.

\heading{Accounting for the exponential factor.}
A root uses polynomially many changes, products, scalar tests and array passes. The program retains the completed roots, always accessing a previous root by its number. It also updates a running product and finally reads its top coefficient. Thus all work is bounded by a polynomial in $n+2$ times $2^t$. The count includes the field, the residual graph, the slot lists and the row schedules.

The number of array entries alone does not bound the size of the integers used to compute them. We next specify how to carry out the computation when intermediate products, shift counts and addresses must fit in words.

\newpage
\section{The uniform word machine}\label{sec:machine}

\heading{Input and output.}
The preliminary program starts with $n$ and an empty heap. It computes $b$ from the order of the field constructed in Section~5. The decision program receives two dimension words and an initial data image. Six logical cells encode the input header, followed by the Boolean matrix in row-major order and the tape. Each entry occupies one cell. The input convention charges one unit per random bit supplied. No field tables, residual graph or substitution schedules occur in the input.

The two programs run with possibly different widths. For a static exponent $d$ and parameter $j$ the logical width is
\[
                  w(d,n,j)=j+d\ell+1 .
\]
The physical width is $w+2$. We take $j=0$ for the preliminary phase and $j=k$ for the decision phase. A terminal state with an empty stack retains its output. The time index used to observe that state is external to the machine.

\heading{Arithmetic.}
A logical word is an unsigned integer in $[0,2^w)$. The instruction set uses comparisons, Boolean operations, addition, truncated subtraction, multiplication, unsigned quotient and remainder, and shifts. Growing operations have an explicit cap. For example, for $M=2^w-1$ and $y>0$, test $x>\lfloor M/y\rfloor$ before multiplying. If the test succeeds, return $M$ in place of the product. Subsequent clipping at a word $z$ gives exactly $\min(xy,z)$. A zero factor gives zero. Addition uses the test $x>M-y$, and computing a power of two first tests whether the shift count reaches $w$. At program sites requiring exact results the proof establishes bounds on the operands and results. A large array index can be clipped at the array length when all out-of-range reads give the same default.

\heading{Programs and arrays.}
The syntax distinguishes polynomial code from code that can make dense passes. Both grades allow loops capped by $(n+2)^r$ for a literal exponent $r$ in the code. The second also allows a pass over $2^{\min(t,k)}$ masks. Both the rank expression and the body of this pass have polynomial grade. Saving a table gives later computations a handle to it. In particular, reading a previous root does not reexecute the code that produced it.

A structural induction constructs code for operations on families of inputs. A loop body uses one piece of code over all positions, with the current index or accumulator available through its frame. Polynomial loops generate the field and the list of surviving vertices. Products, coordinate changes and the two folds for elimination and replay use dense passes with saved intermediate results. A final scan retains the roots and accumulates their product. This gives a single decision program agreeing with the numeric solver on every input of the required dimensions.

\newpage
\heading{Scalar memory.}
A handle represents a number, a pair or an array segment. Three scalar words in a stride of four encode a cell. Thus the scalar locations for logical cell $i$ have addresses $4i,4i+1,4i+2$, all representable in $w+2$ bits. Reserving a segment advances a free pointer. The loop initializes entries in descending index order. The heap invariant states that nested computations preserve the reserved segment and all previously live data. A dispatch needs at most one cell query and four cell stores, hence at most three scalar data reads and twelve writes.

\heading{Control.}
Let $L$ be the length of the fixed program table. The saved frames have depth at most $L$. A bank of $2+20(L+1)$ physical words stores the free pointer, depth, active record and frames. Three more words store a mode tag and two arithmetic registers. A transition unpacks this bank, executes one controller step and packs the result. The memory passes through the encoding unchanged. All scans of labels and records have a bound depending only on the fixed program. The control invariant proves that decoding this representation agrees with the controller after \emph{every} prefix of a run.

A polynomial cap uses a countdown and a product. To compute the binary logarithm the controller repeatedly divides by two, using at most $w+1$ steps in the arithmetic loop. Neither logarithm nor exponentiation is a primitive of this final controller. Each transition has a constant cost in word operations for the fixed code, including the transfers between registers. We count controller transitions, not CPU cycles.

\heading{Space for the computation.}
For code $c$ let $R$ be its structural step bound before expanding the arithmetic loops. Induction on the program bounds $R$ by a polynomial for the first grade and a polynomial times $2^k$ for the second. The dense case uses a polynomial bound on each iteration, including decoding a mask. Polynomial repetition and addition preserve the two bounds. A separate induction simulates execution on a fresh heap with space for the input and the allocation budget. For each fixed program the exponent $d$ can be chosen large enough that for every $k\le n$,
\[
       R\le(n+2)^d2^k,\qquad (n+2)^{20}+2R < 2^{w(d,n,k)} .
\]
The first term on the left in the space inequality covers the header and input arrays. The same choice ensures that literals, polynomial caps and control labels fit. The sampler uses the corresponding bound at $k=0$.

\heading{Time and error.}
Write $B(c)$ for the static bound on the program table length and its literals. With $w=w(d,n,k)$ the observation budget is
\[
             (w+1)(n+2)^d2^k(2B(c)+6).
\]
The simulation proves that the final word has been returned by then. The sampler has the same form with its own exponent $e$ and $k=0$.

\newpage
The field upper bound yields $n^2b\le 2n^2(7+\ell)$, since $128(n+1)\le 2^{7+\ell}$. Taking
\[
                 D=2+\max\{22,3e+5,3d+5\}
\]
covers both observation budgets and the random bits. In detail, the controller overhead and the width factor give exponents $3e+5$ and $3d+5$ for the two phases. The tape charge is at most $(n+2)^{22}$. The final two powers of $n+2$ absorb addition of the three terms. Both physical widths are at most $k+D\ell+3$.

For each graph let $M=2^{bn^2}$ and let $H$ count the tapes on which the terminal bit is one. The preliminary program returns the same width used to specify the tape alphabet. All tapes in that sample space meet the input bounds. Consequently the validation guard used in an intermediate correctness statement has no effect on the counted outputs. Lemmas~\ref{lem:part} and~\ref{lem:detect} and the agreement of the machine with the solver give $H=0$ on no-instances and $128(M-H)<M$ on yes-instances. This proves Theorem~\ref{thm:main}.

\section{Code and formal verification}
The main theorem is \lean{DualColoring.Uniform.Bounded.word\_ram\_trial}.
The names below are relative to \lean{DualColoring.Uniform.Bounded}. In the table, $C$ abbreviates \lean{VM.Scalar.Controller}.
\begin{center}\small
\begin{tabular}{@{}lp{88mm}@{}}
\toprule
Declaration & Verified statement\\
\midrule
\lean{fixed} & One decision program agrees with the numeric solver.\\
\lean{VM.budget} & Space, time and operand bounds hold for fixed code.\\
\lean{Word.log\_trace} & The division loop computes the logarithm.\\
$C$.\lean{Image.faithful} & The scalar image decodes correctly at every step.\\
\lean{standard\_word\_ram} & Both phases fit a common width and time bound.\\
\lean{tape\_budget}, \lean{on\_tapes} & Bit count and transfer to the actual output bit.\\
\lean{word\_ram\_trial} & The joint theorem on uniform tapes.\\
\bottomrule
\end{tabular}
\end{center}
The formal model starts with the input arrays in memory and assumes independent uniform bits. The proof concerns a decision procedure. It does not certify physical entropy generation, compilation to a particular processor, the run time of Lean or the Python implementations.

The project uses Lean 4.26.0 and its standard library. Run \lean{make check} in the topic directory. The following link identifies the public proof revision for this edition.
\par\smallskip\noindent{\footnotesize\href{https://github.com/nikat/ai-math-results/tree/42acd93e678f37e581e7ea95f0e2476331cd7632/results/dual-coloring}{\texttt{Proof revision 42acd93e678f37e581e7ea95f0e2476331cd7632}}}

\heading{Contributions.}
OpenAI ChatGPT and Codex did most of the research, proof development, experiments and writing under the direction of Nikita Miropolskiy.

\end{document}